\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,hmargin=1.08in,top=.97in,bottom=1in,headsep=.2in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{libertine}
\usepackage[libertine]{newtxmath}
\usepackage{microtype,xcolor}
\usepackage[colorlinks=true,linkcolor=teal,citecolor=teal,urlcolor=teal,
 pdfauthor={Josh Winters},pdftitle={A linear mixing bound for the asymptotic rank of graph tensors}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\ind}{\mathrm{ind}}
\newcommand{\ed}{\mathrm{edge}}
\allowdisplaybreaks[2]
\begin{document}
\title[Mixing and graph tensors]{A linear mixing bound for the asymptotic rank of graph tensors}
\author{Josh Winters}
\date{19 December 2026}
\begin{abstract}
Let $\rho$ be the absolute norm of the random walk off constants
on a nonnegatively weighted graph. Under stated assumptions on
tensor prices we bound the graph tensor exponent per unit edge
weight by $1/2+O(\rho)$, uniformly in the graph and the field.
This answers a rate question of Grenfell under these assumptions.
Complete graphs of even order show that the order of the error is sharp.
The proof uses a maximum principle for marginal prices. A second
random neighbor lets us charge a projection onto a box of widths
to the concavity loss in the price of the original edge.
\end{abstract}
\maketitle

\section{Introduction}
Let $w$ be a nonnegative edge weighting of a finite loopless graph
and let $W=\sum_{i<j}w_{ij}>0$. Draw an edge proportionally to its
weight and orient it uniformly, obtaining a pair $(X,Y)$ with
common law $\mu$ at either end. Discard isolated vertices. Let
$\rho$ be the norm of conditional expectation from $Y$ to $X$
on mean-zero $L^2(\mu)$. For a regular graph this is the largest
absolute eigenvalue of normalized adjacency off constants.

Write $\Gamma_{\mathbb F}(w)$ for the graph tensor exponent
over the field $\mathbb F$. In the normalization of \cite{Zhou},
a wire on $ij$ of weight $w_{ij}$ has dimension
$\lceil N^{w_{ij}}\rceil$ and the exponent is measured in base $N$
as $N$ tends to infinity. The tensor is the product of the wires,
with factors grouped at each vertex. Let $L_3(w)$ be the largest
exponent obtained by merging the vertices into at most three
blocks, dropping internal wires. We use the spectral formula for
the exponent and the field and polynomial multiplication inputs
specified in Section~\ref{sec:inputs}.

\begin{theorem}\label{thm:main}
Subject to these inputs,
\[
 1\le \frac{2L_3(w)}{W}\le \frac{2\Gamma_{\mathbb F}(w)}{W}
       \le 1+C_*\rho .
\]
One may take $C_*=63\cdot269^3$.
\end{theorem}

The first inequality follows by a random bipartition and the
second by merging. On the unit-weight complete graph of even
order $n$ a balanced cut gives $2L_3/W\ge 1+1/(n-1)=1+\rho$.
We have made no attempt to optimize the upper constant.

Zhou asks whether three blocks always suffice
\cite[Problem 8.2]{ZhouG}. See \cite{Wang,Gren} for the
three-block formula and exact results. Tomar \cite[Theorem~8.34]{Tomar}
establishes exact equality under the stated spectral hypotheses for
840 of the 853 connected simple unweighted graphs on seven vertices.
Theorem~\ref{thm:main}
leaves this equality open. It addresses a different question,
posed by Grenfell \cite[\S19]{Long}, about the rate of convergence
to $1/2$. His sharp limiting constant $1/\sqrt{2}$ for a geometric
relaxation explains the need for information beyond the metric
comparison and the independent-pair bound.

\subsection{Outline}
At an ordinary spectral point each subset $K$ of sites has a
shared-label price $\delta(K)\le1$. A pair costs its wire
distance $D_{xy}$. It suffices to bound $R=2\E D_{XY}$.
We prove the following estimate for any symmetric pair law,
including laws with loops. All prices on restrictions stay in the
units of the original point. In particular we can identify
coincident sites, since passing to a quotient decreases the
class of test functions defining $\rho$.

\begin{proposition}\label{prop:local}
Let $K$ be a set of $m\ge2$ distinct sites of positive marginal
mass, and write $K+x=K\cup\{x\}$. Put
\[
 e_x=\delta(K+x)-\delta(K),\qquad d=\E e_X,\qquad M=\delta(K)+d.
\]
If $M\ge1/2$, then for any $0<s\le1$,
\begin{equation}\label{eq:local}
 \frac{R}{1+6s}\le M+72000\left[
 s+\frac ds+\max(1,ms)(1+d/s)\frac{\rho^2}{s}\right].
\end{equation}
\end{proposition}

Represent each endpoint by a probability on $K$ at cost $e_x$.
A direct covariance estimate on the resulting matrix loses
$\sqrt m$ because its rank can be $m$. We instead insert the
probability at scale $s$ into a concave profile. A network from
the price maximum principle measures how much this insertion
saves. The saving controls a quadratic form for increments bounded
by the current widths. Projecting larger increments into this box
requires a second estimate, for which we choose the ground of the
network to be a second neighbor. This makes the cost of projection
payable from the very same saving. The proof of
Proposition~\ref{prop:local} occupies Sections~\ref{sec:retained}
through~\ref{sec:finish}.

\begin{proof}[Proof of Theorem~\ref{thm:main} from Proposition~\ref{prop:local}]
We may assume $R>1$. Retain two sites of distance greater than
$1/2$ throughout, so $M>1/2$. For $\rho=0$ independence gives
$R\le1$ by the quadratic bound of \cite{Zhou}. One can also use
\eqref{eq:local} with all sites retained and send $s$ to zero.
Otherwise fix $a=269$, $C=a^2\ge72000$ and
$N=\lceil10a/\rho\rceil$. For $m\le N+1$ put
$s=\max(\rho,\sqrt d)$. Then $d/s\le\sqrt d$ and
$\max(1,ms)\rho^2/s\le(10a+2)\rho$. Since $R\le2$, removing
the denominator on the left costs at most $12s$. Thus
\[
 R\le\delta(K)+15C\sqrt d+40a^3\rho .
\]
Starting with the fixed pair, adjoin $j$ independent samples
from $\mu$ and call the resulting set $K_j$. For
$M_j=\E\delta(K_j)$ we have $\E d(K_j)=M_{j+1}-M_j$, even
with repeated samples. For $0\le j<N$ Jensen's inequality gives
\[
 R-40a^3\rho\le M_j+15C\sqrt{M_{j+1}-M_j}.
\]
If the left side exceeds one, set $z_j=R-40a^3\rho-M_j>0$.
Then $z_j^2\le(15C)^2(z_j-z_{j+1})$, whence
$1/z_{j+1}-1/z_j\ge1/(15C)^2$. Summing gives
$z_N\le(15C)^2/N\le(45/2)a^3\rho$. As $M_N\le1$, taking
the spectral supremum proves the claim.
\end{proof}

\section{Polynomial inputs for the mixing estimate}\label{sec:inputs}

We derive the comparisons for a single normalized tensor spectral
point.  They hold simultaneously on all its restrictions, in the
original price units.  The argument uses only ordinary polynomial
multiplications.  In particular we will need neither a second
derivative theorem for their limiting prices nor uniqueness of
maximizers at specified input costs.

\subsection{Tensor facts used}

For the passage to graph tensors we use Strassen's spectral duality
in the form of \cite[Proposition~3]{Wang},
\[
               \Gamma_{\mathbb F}(w)
                   =\max_{\varphi}\sum_{i<j} w_{ij}D_{ij}.
\]
Here $\varphi$ ranges over normalized spectral points on the given
sites over $\mathbb F$, and $D$ is evaluated at $\varphi$.  Such a
point is a nonnegative real semiring homomorphism for direct sums
and sitewise tensor products, monotone under local linear maps
and taking value two on the binary diagonal over all sites.
Write $H(T)=\log\varphi(T)$ with natural logarithms, so a common
$q$-valued diagonal on $U$ has price $\delta(U)\log q$.  The rates
are nondecreasing in $U$, zero on singletons, at most one, and
$D_{ij}=\delta(\{i,j\})$.  Recall that one may remove a site from
a diagonal by contracting its factor against the all-ones vector.
The alphabet law follows from monotonicity and multiplicativity
by comparing powers of two alphabet sizes.  A wire through an
intermediate site restricts to a direct wire, giving the triangle
inequality.  For estimates of wire sums one may therefore keep
one representative per zero-distance class.  Take distinct sites
from now on and set $D_{ii}=0$.

We use additivity of $H$ on tensor products and monotonicity under
local linear maps and the polynomial degenerations cited below.
An ordinary sum of $b$ tensors costs at most the largest log price
plus $\log b$, by direct sum on the whole placement followed by
local maps.  On a subset, all other factors are one-dimensional.
We work over an algebraically closed field, using price-preserving
extension from $\mathbb F$ if necessary \cite[Lemma~2.38]{ZhouG}. Only the
prices of tensors over the original field need to be preserved.
The auxiliary maps may use the extension field.

For $d=\delta(U)>0$, $\exp(H/d)$ on nonzero tensors supported on
$U$, extended by zero at zero, is a normalized spectral point
on $U$ \cite[Lemma~2.32]{ZhouG}. Indeed expand the $n$th tensor
power of $A\oplus_U B$ by the number $j$ of copies of $A$.
After padding, each type has log price
$jH(A)+(n-j)H(B)+d\log\binom nj$ by grouping identical products
with a diagonal on $U$. The full log price lies between the
maximum of these and that maximum plus $\log(n+1)$, by restriction
and the ordinary sum bound. Dividing by $n$ and taking limits
gives $H(A\oplus_U B)=d\log(\exp(H(A)/d)+\exp(H(B)/d))$.
We use the following two polynomial inputs.

\begin{enumerate}
\item On $U$, at output $k\in U$, let $T_m(r)$ multiply polynomials
of total degrees at most $r_i$ in $m$ variables, one polynomial at
each $i\in U\setminus\{k\}$, retaining the entire output.  For
$|U|\ge2$ put $d=\delta(U)>0$.  The continuum profile lemma
\cite[\texttt{contact.tex}, lines 22--89]{MM} gives a continuous
function $P=P^U_k$ of positive genuine widths with
\begin{equation}\label{eq:fixedvars}
 H(T_m(\lfloor Nx\rfloor))
     =md\log N+mP(x)-d\log(m!)+o(1)
\end{equation}
as $N\to\infty$ for each fixed $m$.  We use the formula in the
units of $U$, so the universal terms of the normalized formula
are multiplied by $d$.  In particular $P(cx)=P(x)+d\log c$.
The same limit holds for any degrees with $r/N\to x$, by
monotonicity and continuity.  We allow a dummy coordinate $x_k$
ignored by $P$.

\item We use the entropy bound for aligned partial sums and the
two polynomial degenerations of
\cite[Corollary~3.5, Lemmas~4.4 and~4.7]{Zhou}.  We specify their
consequence before differentiating.  Fix $j\ne k$, put
$D=D_{kj}$, and keep all widths off $j,k$ fixed, of sum $s$.
Set
\[
 A(t)=\exp(P^U_k(x_j=t)/D),\qquad
 B(t)=\exp(P^U_j(x_k=t)/D).
\]
Then $A,B$ are concave and
\begin{equation}\label{eq:threesectors}
 A(3t+s)\ge 2A(t)+B(t),\qquad B(3t+s)\ge 2B(t)+A(t).
\end{equation}
Indeed only $j,k$ carry the sector index.  Maximizing the
entropy lower bound $\sum_b \pi_b H_b-D\sum_b\pi_b\log\pi_b$
over the block probabilities gives $D\log\sum_b\exp(H_b/D)$
for block prices $H_b$.
In the two-block degeneration the extra binary wire at the
central length thus gives twice the exponential price against
the sum at the two neighboring lengths.  Lattice concavity
passes to the limit by linear interpolation and
\eqref{eq:fixedvars}.  In the three sectors the middle one
interchanges input $j$ and output $k$. In the notation of
\cite[Definition~4.6]{Zhou}, reverse the shared indices
$i_b$ of lengths $a_b$ in this block alone when evaluating its
individual price. The relation $y+\sum_b i_b=\sum_b(a_b-1)+r$
becomes $y=r+\sum_b i_b$. Thus the aligned partial sum gives
\eqref{eq:threesectors} by the same limit.  See also
\cite[\texttt{contact.tex}, lines 120--166]{MM}. For two sites both functions are
$t$ by the single wire formula.
\end{enumerate}

\subsection{The three comparisons}

\begin{proposition}\label{prop:inputs}
Use $G^U_{k*}=\nabla P^U_k$ with a zero dummy entry, and use the
zero profile and row on a singleton.  Under the above inputs the
following assertions hold.
\begin{enumerate}
\item The profiles are concave and continuously differentiable on
positive widths.  The gradient is positive on genuine coordinates,
scales inversely under common dilation, and satisfies
$G^U_{k*}(x)x=\delta(U)$.  At common widths $x$ on $U$,
\begin{equation}\label{eq:wire}
 4D_{kj}\le\Big(\sum_{i\in U}x_i\Big)
      \big(G^U_{kj}(x)+G^U_{jk}(x)\big).
\end{equation}

\item Let $g=G^U_{k*}(p)$ and let $f^a=G^{V_a}_{y_a*}(w^a)$ be a
finite list of rows with $V_a\supseteq U$, each at its own positive
widths.  For $\alpha_a\ge0$ form $F=\sum_a\alpha_a f^a$ on $U$.
If $\max_{j\in U}(F_j-g_j)>F_k$, then at some maximizing $i$,
\begin{equation}\label{eq:maximum}
                   p_i\sum_{a:y_a\ne i}\frac{\alpha_a}{w^a_i}\ge1 .
\end{equation}

\item For $K\ne\varnothing$ and $i\notin K$ there is a single
probability $b_i$ on $K$ such that at every output $y$ on
every $V'\supseteq K\cup\{i\}$ and all positive widths $w$,
\begin{equation}\label{eq:action}
 w_i\big(G^{V'}_{yi}(w)-G^{V'}_{y*}(w)b_i\big)
              \le\delta(K\cup\{i\})-\delta(K).
\end{equation}
Extend $b_i$ by zero off $K$.
\end{enumerate}
\end{proposition}

\subsection{Supergradients and the wire comparison}

For rational $0<a<1$ take $m$ with $am$ integral. In the multiplication at
$ax+(1-a)z$ restrict the first $am$ variables to total degree
bounds $\lfloor Nax\rfloor$, the others to
$\lfloor N(1-a)z\rfloor$.  This gives the product of the two
multiplications by grouping the variables, since the sum of
the two degree bounds fits at each input.  By \eqref{eq:fixedvars},
$P(ax+(1-a)z)$ is at least $aP(x)+(1-a)P(z)$ plus
\[
 d\left(a\log a+(1-a)\log(1-a)+m^{-1}\log\binom{m}{am}\right).
\]
Send $m$ to infinity and use continuity.  Thus supporting
supergradients exist everywhere in the positive orthant.
Each supergradient $f$ at $x$ satisfies $f\cdot x=d$ by dilation,
and $f/c$ supports at $cx$.

The positive concave functions in \eqref{eq:threesectors} have
finite limiting slopes at infinity, equal by those inequalities.
Write $v$ for this slope.  Adding the inequalities and iterating
at $3^l(t+s/2)-s/2$ gives $A(t)+B(t)\le (2t+s)v$.  Since
$A(t)-tv$ and $B(t)-tv$ are nondecreasing, comparison at the
larger of $b,c$ gives $A(b)+B(c)\le (b+c+s)v$.  Every forward
secant of $A$ has slope at least $v$.  Consequently for any
supergradient $f$ of $P^U_k$ at $x$, taking $b=x_j$, $c=x_k$,
\[
 \Big(\sum_{i\in U}x_i\Big) f_j
 \ge D_{kj}\left(1+\exp\frac{P^U_j(x)-P^U_k(x)}{D_{kj}}\right).
\]
This proves positivity and gives \eqref{eq:wire} by swapping
$k,j$ and adding.  We shall prove \eqref{eq:maximum} for arbitrary
supporting supergradients, which will imply differentiability.

\subsection{Homogeneous polynomials at supporting costs}

Let $M_b(r)$ denote multiplication of homogeneous polynomials of
degrees $r_i\ge0$ in $b$ variables.  For a supergradient $f$ of
$P$ at $x$ and $N>0$ we claim
\begin{equation}\label{eq:homogeneous}
 \frac{H(M_b(r))-f\cdot r/N}{b}
 \le d\log N+P(x)+\frac{\sum_j f_j}{N}.
\end{equation}
A homogeneous input at the output site may also be allowed,
since it multiplies into the output locally at zero cost.

Here is a finite interpolation proof.  Take $q$ distinct field
elements in a set $E$, let $h(X)=\prod_{a\in E}(X-a)$, and let
$L_u(X)$ denote the product Lagrange polynomial for
$u\in E^b$.  At site $i$ encode independent homogeneous inputs
$A_{i,u}$ of degree $r_i$ by the single polynomial
\[
 \sum_{u\in E^b}L_u(X) A_{i,u}
        \left(\frac{h(X_1)}{h'(u_1)},\ldots,
              \frac{h(X_b)}{h'(u_b)}\right).
\]
At $X=u+Z$ all terms below degree $r_i$ in $Z$ vanish and the
degree $r_i$ part is $A_{i,u}(Z)$.  The derivatives in the
denominators are nonzero even in positive characteristic.
Extracting degree $\sum_i r_i$ at every point of the grid from
the product therefore gives $M_b(r)$ tensored with a diagonal
of alphabet size $q^b$ on $U$.
Each input degree is at most $qr_i+b(q-1)$, whence
\[
 bd\log q+H(M_b(r))\le H(T_b(q(r+b\mathbf1))).
\]
Send $q\to\infty$ with $r,b$ fixed.  By \eqref{eq:fixedvars}
the right side after subtraction of $bd\log q$ tends to
$bP(r+b\mathbf1)-d\log(b!)$.  Evaluate the supporting plane at
$(r+b\mathbf1)/(Nb)$ and use $f\cdot x=d$ and
$\log(b!)\ge b\log b-b$ to obtain \eqref{eq:homogeneous}.

\subsection{A maximum principle from a simultaneous substitution}

Suppose first that the maximum of $F-g$ is strict at $i\ne k$.
Drop all rows with output $i$.  They vanish there and are
nonnegative elsewhere, so strictness persists.  Some positive
weight remains.  Replace $w^a$ by $w^a/w_i^a$ and its coefficient
by $\alpha_a/w_i^a$, scaling the supporting row accordingly.
It suffices to prove $l p_i\ge1$ for $l$ rows of coefficient
one, each with $w_i^a=1$.  Indeed approximate the new coefficients
by rationals preserving strictness, clear denominators by a factor
$c$, and repeat rows.  Scale $g$ by $c$ at widths $p/c$, then
pass to the limit in the rational coefficients.

In the unit case put
\[
 \sigma=(F_i-g_i)-\max_{j\in U\setminus\{i\}}(F_j-g_j)>0.
\]
We will move $R$ factors at $i$ out of each ordinary multiplication
into an auxiliary one on $U$ at output $k$.  The same auxiliary
factor must serve all $l$ multiplications.  We first explain how
to keep the number of auxiliary variables nearly linear in the
number of original variables.

\subsubsection*{Compression.}
For $l$ lists $X_a=(X_{a,0},\ldots,X_{a,m})$ let
$\Phi_0,\ldots,\Phi_{lm}$ be the coefficients in $Z$ of
\[
                  \prod_{a=1}^l \Big(\sum_{j=0}^m X_{a,j}Z^j\Big).
\]
There is an integer $L=L(m,l)$ such that every polynomial
homogeneous of degree $b\ge L$ in each list is a linear combination
of products of $b-L$ coefficients times monomials of degree $L$
per list.
Indeed a prime ideal containing all coefficients contains one
entire list, by working over the quotient domain.  Each monomial
$M$ using one variable per list thus has a power $M^{n_M}$ in
the coefficient ideal, by the characterization of its radical.
The powers can be chosen over the original field $\mathbb F$.
Take $L=1+\sum_M(n_M-1)$.  Each monomial of multidegree
$(b,\ldots,b)$ for $b\ge L$ factors into $b$ such monomials
and belongs to the ideal.  Taking multihomogeneous parts expresses
it in terms of the coefficients with degree $b-1$ in each list
left over.  Iterate to obtain the assertion.

\subsubsection*{The experiments.}
Fix $m$, put $h=lm+1$, take $N$ a sufficiently large integer
and define degree bounds
\[
 r^a=\lfloor Nm w^a\rfloor,\qquad q=\lfloor Nh p\rfloor .
\]
Set the respective dummy entries to zero.  Take $t$ copies of
each ordinary $T_m^a(r^a)$ and of the auxiliary $T_h^*(q)$.
For each ordinary list homogenize each block to its indicated
degree with one additional variable shared across all $t$ blocks
of that list.  Thus we use $tm+1$ variables per ordinary list.
Likewise homogenize the auxiliary blocks in $th+1$ variables $W$.
At the end setting each homogenizer to one recovers the separate
blocks, because their other variables are disjoint.

At $i$ each block has degree $Nm$ in each ordinary list.
Use the compression in each block, counting its own homogenizing
factors before sharing the extra variable.  Replace each selected
$\Phi_j$ by the corresponding auxiliary variable of that block.
This introduces
\[
                         R=t(Nm-L)
\]
new factors in $W$, and removes $R$ degrees from each ordinary
list at $i$.  The replacement is one local linear map prescribed
on the original basis before the homogenizers are identified.
Regard $\Phi$ as a vector indexed by $W$, with zero in the
auxiliary homogenizer coordinate.

For each original auxiliary input make the substitution
$W\mapsto W-\Phi$, leaving the new $R$ factors unchanged.
After auxiliary multiplication substitute $W\mapsto W+\Phi$
at $k$ and project to total $W$-degree $t\sum_j q_j$.
As polynomial identities, the substitutions on the original
inputs cancel and projection forces all the new factors to use
$\Phi$.  This restores the desired original products.

\subsubsection*{Local implementation and charges.}
Expand the input substitutions according to the total numbers
$b_j$ of original auxiliary factors replaced at $j$, with
$b_k=0$ and $b$ extended by zero off $U$.  In one such sector
the auxiliary homogeneous multiplication has degrees
$tq-b+R e_i$, where $e_i$ is a coordinate vector.  The output
projection uses $a_0=R-\sum_j b_j$ factors of $\Phi$.
Discard zero sectors, so $a_0\ge0$.  Each ordinary homogeneous
multiplication then has degrees
\[
                  t r^a-R e_i+b+a_0 e_k .
\]
These multiplications suffice by local maps.  The input expansion
feeds the corresponding polynomial factors into the ordinary
inputs at the same site.  The auxiliary output map at $k$ feeds
the $a_0$ factors into the ordinary multiplications there.
At an ordinary output any such factors are multiplied in locally.
All intermediate contractions take place at a single site each,
also when the output sites differ across the lists.  Only the
counts $b_j$ index sectors.  In particular there are polynomially
many in $t$ for fixed $m,N$.

Use the same supporting costs $f^a/N,g/N$ before and after the
substitution.  The change in total degree charge times $N$ is
\[
 \begin{aligned}
 &-(F_i-g_i)R+\sum_{j\in U}(F_j-g_j)b_j+F_k a_0\\
 &\hspace{8mm}\le-\sigma(R-b_i)
                  \le-\sigma t(Nm-L-q_i),
 \end{aligned}
\]
since $g_k=0$ and $b_i\le t q_i$.  The price of the original
product is bounded by the largest sector price plus $O(\log t)$.
Subtract its original degree charge, use
\eqref{eq:homogeneous} on each multiplication in each sector,
divide by $t$, and let $t\to\infty$.  With
$d_a=\delta(V_a)$ and $d_*=\delta(U)$ this gives
\[
\begin{aligned}
 &\sum_a\big[H(T_m^a(r^a))-f^a\cdot r^a/N\big]
       + H(T_h^*(q))-g\cdot q/N
       +\sigma(Nm-L-q_i)/N\\
 &\quad\le m\sum_a\left[d_a\log N+P^{V_a}_{y_a}(w^a)
                          +\sum_j f^a_j/N\right]\\
 &\qquad\quad + h\left[d_*\log N+P^U_k(p)+\sum_j g_j/N\right].
\end{aligned}
\]
Now send $N$ to infinity with $m$ fixed, so the compression
threshold is fixed too.  Apply \eqref{eq:fixedvars} on the left
at scales $Nm,Nh$ and cancel using Euler's identity.  Writing
$E(b)=b-b\log b+\log(b!)$, we get
\[
              \sigma(m-hp_i)\le E(m)\sum_a d_a+E(h)d_* .
\]
Since $E(b)=O(\log(b+1))$, division by $m$ and passage to
$m\to\infty$ give $l p_i\ge1$ as claimed.

\subsubsection*{Ties and differentiability.}
If the maximum lies strictly above the value at $k$ but is tied,
perturb $F$ by a vanishing positive multiple of a positive
combination of supporting rows on $U$ separating all sites.
Indeed a row with output $j$ separates $j$ from every other
site by positivity, so we need only avoid finitely many proper
hyperplanes in the coefficients.  Along a sequence of perturbations
one strict maximizing index stays fixed, and passing to the
limit proves \eqref{eq:maximum} there.

Take two supporting rows $f,g$ at the same output and widths
$w,p$ on $U$, with $w\ge p$.  For $0<\alpha<1$,
$\alpha f-g$ cannot have positive maximum, by
\eqref{eq:maximum}.  Hence $f\le g$.  At $w=p$ the reverse
comparison gives uniqueness of the supergradient and hence
differentiability of the concave profile.  The gradients are
coordinatewise nonincreasing, and continuous by comparison at
$(1\pm\epsilon)p$ and inverse scaling.

\subsection{One simultaneous substitution law}

Fix $K,i$ as in \eqref{eq:action} and put $U=K\cup\{i\}$,
$k\in K$.  At output $k$ take width $a>0$ at $i$ and a common
width $M$ on $K$.  With $g$ the resulting row, we first show
\begin{equation}\label{eq:twoscales}
                 a g_i\ \longrightarrow\
                 \delta(U)-\delta(K)\qquad(M\to\infty).
\end{equation}
For singleton $K$ this is Euler's identity.  Otherwise let
$J=K\setminus\{k\}$.  The derivative of the profile with respect
to $\log M$ is $M\sum_{j\in J}g_j=\delta(U)-a g_i$.
It is nondecreasing in $M$ by gradient monotonicity.
The profile itself is $\delta(K)\log M+O_a(1)$ as $M\to\infty$,
by the following elementary two-scale comparison.

In the univariate multiplication of scale $N$ put
$b=1+\lfloor N(a+|J|)\rfloor$.  For $M\ge1$ split exponents at
the enlarged inputs into residue modulo $b$ and quotient.
Multiply the two parts in separate variables and substitute
$Z^b$ for the high variable at the output.  The low multiplication
uses all degree bounds $b-1$.  Its price is at most
$\delta(U)\log N+O_a(1)$ by interpolation.  The high one uses
only $J$ with degrees at most $\lceil M\rceil$, costing at most
$\delta(K)\log(1+|J|\lceil M\rceil)$ by interpolation.  Conversely
keep low degree bounds $\lfloor Na\rfloor$ at $i$ and $N$ on $J$.
Their total is below $b$, so high and low outputs can be decoded
separately.  High degrees through
$\lfloor N(M-1)/b\rfloor$ on $J$ fit, and evaluation at one more
than that many distinct points gives a diagonal on $K$ by
interpolating the inputs.  The low multiplication has price
$\delta(U)\log N+O_a(1)$ by \eqref{eq:fixedvars}.
Taking $N\to\infty$ for each fixed $M$ proves the asserted
growth.  Thus the monotone derivative tends to $\delta(K)$,
giving \eqref{eq:twoscales}.

Take any finite family of rows in \eqref{eq:action} with
$y\ne i$.  Normalize $w_i=1$ by scaling, so the new row is
$w_i$ times the original.  For any convex combination $F$ of
these normalized rows use \eqref{eq:maximum} against the row
above with $0<a<1$.  The maximum of $F-g$ must be attained on
$K$, since at $i$ the left side of \eqref{eq:maximum} would be
$a<1$.  Consequently $F_i\le \max_{j\in K} F_j+g_i$.  Let
$M\to\infty$ and then $a\uparrow1$.  By \eqref{eq:twoscales},
\[
              F_i\le\max_{j\in K} F_j+\delta(U)-\delta(K).
\]
The convex hull of the columns on $K$ of the finite family must
meet the upper orthant based at column $i$ minus
$(\delta(U)-\delta(K))\mathbf1$.  Otherwise strict separation
gives a nonnegative separator, which after normalization contradicts
this inequality.  This yields a common probability on $K$ for the
finite family.  Compactness of the probability simplex gives one
law for all rows at once.  Output $i$ is automatic by nonnegativity.
This completes Proposition~\ref{prop:inputs}.
\section{Networks from the price maximum principle}\label{sec:network}

Fix a set $U$ of distinct sites and a ground $k\in U$. Write
$I=U\setminus\{k\}$ and suppose $I\ne\varnothing$. Denote the log
profile at output $k$ by $P$ and write its gradient as a column
$g(p)=(G^U_{kj}(p))_{j\in U}$, with $g_k(p)=0$. The width vector
$p>0$ here has coordinates in $I$ only. A test row $f$ will mean
$(G^V_{yj}(w))_{j\in U}$ for any $V\supseteq U$, output $y\in V$
and positive widths $w$ on $V$, again written as a column.

\begin{lemma}[Directed triangle and restriction]\label{lem:network-triangle}
If $w_i\ge p_i$ on $I$, then
\begin{equation}\label{eq:network-triangle}
                 f_j\le f_k+g_j(p) \qquad (j\in U).
\end{equation}
In particular, at fixed output the retained prices can only decrease
when widths increase or sites are added. The gradient is locally
Lipschitz on the positive orthant.
\end{lemma}

\begin{proof}
Compare $f$ with $g((1-\eta)p)$ for $0<\eta<1$. If the maximum
of the difference exceeds its value $f_k$ at the ground, the price
maximum principle gives a maximizing $i\in I$ with
$(1-\eta)p_i\mathbf1_{\{i\ne y\}}/w_i\ge1$, which is impossible.
Let $\eta$ decrease to zero and use inverse homogeneity.
Taking $y=k$ gives the restriction and monotonicity assertions.
On a compact positive box the prices are bounded by monotonicity.
For two nearby widths $p,p'$ in the box, put
$r=\max_i |p'_i-p_i|/p_i<1/2$. Comparing with $(1\pm r)p$ bounds
$g(p')$ between $g(p)/(1+r)$ and $g(p)/(1-r)$, proving the claim.
\end{proof}

A grounded Laplacian on $I$ is a symmetric positive definite matrix
$L$ with nonpositive off-diagonal entries and nonnegative row sums.
Extend it to $\mathcal L$ on $U$ by zero row and column sums.
We call $L$ \emph{admissible at $p$} if
\begin{equation}\label{eq:admissible-network}
       Lg(p)_I=p,\qquad
       (\mathcal L f)_i\le c_i,\qquad
       c_i=\mathbf1_{\{i\ne y\}}p_i^2/w_i \quad (i\in I)
\end{equation}
for every test row, including rows at output $k$.

\begin{proposition}\label{prop:admissible-networks}
At each $p>0$ the admissible networks form a nonempty compact
convex set. The correspondence has closed graph. On each compact
positive box there are constants $0<\lambda\le C<\infty$ such that
$\lambda\operatorname{Id}\preceq L\preceq C\operatorname{Id}$
for all admissible $L$.
\end{proposition}

\begin{proof}
By Rademacher's theorem $g$ is differentiable almost everywhere.
At such a point put $B=-Dg_I(p)$. It is positive semidefinite by
concavity of $P$ and symmetric because $g_I$ is a gradient.
Indeed integrating its first-order expansion around a shrinking
coordinate square gives equality of opposite mixed entries.
Homogeneity gives $Bp=g(p)_I$.

Fix a test row and put $b=f_I-f_k\mathbf1$. For every $u\in\mathbb R^I$,
\begin{equation}\label{eq:network-maximum}
 \max_{i\in I}(b+Bu)_i>0
 \quad\Longrightarrow\quad
 u_i+c_i\ge0\ \text{at some maximizing }i.
\end{equation}
Compare $g(p)+t f$ with $g(p+tu)$ for small $t>0$. Subtract
the difference at the ground and divide by $t$. The result on $I$
converges to $b+Bu$, so under the displayed hypothesis the maximum
strictly exceeds the ground value for small $t$. At a maximizing
$i$ supplied by the two-row maximum principle,
\[
   (p_i+t u_i)\big(1/p_i+t\mathbf1_{\{i\ne y\}}/w_i\big)\ge1 .
\]
Pass to a sequence $t\downarrow0$ with a common such $i$ and take
first-order terms. This proves \eqref{eq:network-maximum}. Omitting
the row $t f$ gives the same implication with $b=c=0$.

For $\epsilon>0$ put $L_\epsilon=(B+\epsilon\operatorname{Id})^{-1}$.
If $(B+\epsilon\operatorname{Id})u$ had a nonnegative maximum at
an index with $u_i<0$, then $Bu$ would have a strictly larger
positive maximum and every maximizer would have negative $u$ entry.
This contradicts the one-row implication. Taking right sides $-e_j$
and $\mathbf1$ gives the off-diagonal signs and nonnegative row
sums of $L_\epsilon$. Now choose $u=-L_\epsilon(b+\epsilon c)$.
Then $b+Bu=-\epsilon(u+c)$, so a positive maximum would contradict
\eqref{eq:network-maximum}. Thus
\begin{equation}\label{eq:network-regularization}
                       L_\epsilon(b+\epsilon c)\le c .
\end{equation}

The limit $N=\lim_{\epsilon\downarrow0}\epsilon L_\epsilon$ is the
orthogonal projection onto $\ker B$. It retains the signs and row
sum inequalities and annihilates $g(p)_I=Bp$. In the identity
\[
 v^\top Nv=\sum_{i<j}(-N_{ij})(v_i-v_j)^2+
                   \sum_i (N\mathbf1)_i v_i^2
\]
take $v=g(p)_I>0$ to obtain $N\mathbf1=0$. Multiplying
\eqref{eq:network-regularization} by $\epsilon$ and taking limits
gives $Nb\le0$, hence $Nb=0$ by symmetry and zero row sums.
For each $i\in I$ use a test row on $U$ with output $i$.
Its $b_i$ differs from every other $b_j$ by positivity of genuine
prices. The identity with $v=b$ forces $N_{ij}=0$ for every $j\ne i$.
Thus $N=0$. Taking limits in \eqref{eq:network-regularization}
now gives \eqref{eq:admissible-network} with $L=B^{-1}$, since
$Lb=(\mathcal L f)_I$.

We next bound all admissible networks on a compact positive box.
The ground degree $\mathcal L_{kk}=\mathbf1^\top L\mathbf1$ is at
most $\sum_i p_i/\min_{i\in I}g_i(p)$ by the load equation.
For each $j\in I$ fix a test row on $U$ at output $j$ and fixed
positive widths. Then
\[
 \begin{aligned}
 \sum_{\ell\ne j}(-\mathcal L_{j\ell})f_\ell
      &=-(\mathcal L f)_j=\sum_{i\ne j}(\mathcal L f)_i\\
      &\le \mathcal L_{kk}f_k+\sum_{i\in I\setminus\{j\}}c_i .
 \end{aligned}
\]
As $f_\ell>0$ for $\ell\ne j$, all conductances are uniformly
bounded. Here we used continuity and strict positivity of $g_I$
on the box.

Any limit along convergent widths in the box retains the signs,
load equation and test inequalities. The limiting network must
be connected to $k$, since a component disjoint from $k$ would
have zero total Laplacian load, contradicting $p>0$ there.
Its grounded block is therefore positive definite by the sum of
squared differences over edges. This proves closedness and the
uniform lower eigenvalue bound by compactness. Taking limits from
differentiability points gives existence everywhere. Convexity at
fixed $p$ follows from the defining conditions.
\end{proof}

\begin{corollary}[Curvature at positive widths]\label{cor:network-curvature}
For any admissible $L$, let $B=L^{-1}$. Then $B$ is entrywise
nonnegative, $Bp=g(p)_I$, and for $0\le w\le p$,
\begin{equation}\label{eq:network-curvature}
     g(p)_I^\top w-P(p+w)+P(p)\ge(1-\log 2)w^\top B w .
\end{equation}
The same bound holds with a dummy increment at $k$ when $B$ is
extended by a zero row and column there.
\end{corollary}

\begin{proof}
A solution to $Lv\ge0$, extended by $v_k=0$, cannot have a
negative minimum. Such a minimum would propagate to all neighbors
and hence to the ground. This proves the inverse sign, and the
load equation gives $Bp=g(p)_I$. Apply \eqref{eq:admissible-network}
at output $k$ with widths $p+r w$ and multiply by $B$ to get
\[
 g(p)_I-g(p+r w)_I\ge
 B\left(\frac{r p_i w_i}{p_i+r w_i}\right)_{i\in I}
 \ge\frac r{1+r}B w\qquad(0\le r\le1).
\]
Pair with $w$ and integrate over $r$. The dummy assertion follows
from independence of the profile from the output width.
\end{proof}
\section{Projection using a second neighbor}\label{sec:retained}

Use the notation of Proposition~\ref{prop:local}. Fix $0<s\le1$ and put
\[
 D_0=d/s,\qquad Q=\max(1,ms)(1+D_0)\rho^2/s,\qquad T=s+D_0+Q.
\]
Subscript $\ed$ denotes the given symmetric pair $(X,Y)$ and
$\ind$ the independent product with the same marginals. In either
case draw $k$ by the original transition probabilities $\Pi_{X*}$,
independently of $Y$ conditional on $X$. In particular $(X,k)$
always has the edge law. Under the product law $Y$ is independent
of $(X,k)$.

Choose substitution probabilities $b_x$ as in \eqref{eq:action}
on $K$ with charges $e_x$, taking the identity on $K$. Write
$u=\E b_X$ and $q_x=s b_x$. At positive probability widths $p$
on $K$, let $Z_y$ be the gradient row on columns $K$ at output
$y$ on $K+y$. Let $F_y^k$ be the row after adding $k$ at width
$s$ if $k\notin K$, again restricted to $K$. An output width is
dummy. For $A=Z_y,F_y^k$ denote its log profile in the retained
widths by $P_A$, and set
\[
 \kappa_A(q)=Aq-P_A(p+q)+P_A(p)\ge0,\qquad q\ge0 .
\]
We suppress indices on $Z,F$ inside $\kappa$ when clear.
Write $h=\E Z_Y^\top$. Euler gives $p^\top h=M$.

\subsection{Choosing the widths and networks together}
For every $k$ use an admissible network at $p$ on $K+k$ with
ground $k$, grounded matrix $L^k$, extension $\mathcal L^k$ and
inverse $B^k$ on $I=(K+k)\setminus\{k\}$. In expressions on $K$
pad $B^k$ by zeros at the dummy if needed. Thus $B^kp=Z_k^\top$.

Given $k,x$, minimize
$t^\top L^k t/2+(p_I-q_{x,I})^\top t$ over $t\ge0$ on $I$.
The minimizer is unique. Set $w_I=q_{x,I}-L^k t$ and extend
$t,w$ by zero at $k$. Optimality gives $w_I\le p_I$ and
$t^\top(p-w)=0$. Wherever $t_i=0$, the off-diagonal signs give
$w_i\ge0$, and elsewhere $w_i=p_i$. Extend $p,q_x$ by zero
outside $K$ as needed. The row sums of $L^k$ are nonnegative,
so with $\ell=s-\one^\top w$ and $c_{kx}=p^\top t$,
\begin{equation}\label{eq:project}
 q_x-w=\mathcal L^k t+\ell\mathbf e_k,\quad
 0\le w\le p,\quad 0\le\ell\le s,\quad Z_k(q_x-w)=c_{kx}.
\end{equation}
The last equality uses \eqref{eq:admissible-network}.
Restore the missing mass by $b_k$, setting
\[
 a_x=\E[w/s\mid X=x],\quad r_x=\E[\ell b_k/s\mid X=x],\quad
 v_x=a_x+r_x,\quad v=\E v_X,\quad c=\E c_{kX}/s .
\]
Thus $v_x$ is a probability, $s a_x\le p$ and
$r_x\le\sum_k\Pi_{xk} b_k$ coordinatewise.

Fix $\alpha=1/8$. Choose $p$ and the networks so that
\begin{equation}\label{eq:equil}
 (1+M)p=(1-\alpha)u+\alpha v+p\odot h ,
\end{equation}
where $\odot$ is coordinatewise multiplication. To justify this,
$u>0$ since $K$ lies in the marginal support. Take the simplex
truncated by $p\ge u/4$ and a product of compact convex sets
of grounded matrices satisfying the uniform eigenvalue bounds
of Proposition~\ref{prop:admissible-networks} on this simplex.
At each tuple return the right side of \eqref{eq:equil} divided
by $1+M$, together with all admissible networks at the current
$p$. The probability update uses the current matrices, even
when these are not admissible. The signs alone give the probability
property of $v_x$. The minimizers vary continuously by uniform
strict convexity and boundedness of the relevant sublevel sets.
The update therefore varies continuously and stays in the
truncated simplex by Euler and $M\le1$. The correspondence has
nonempty compact convex values and closed graph. Kakutani's
theorem applies.

Write $J=h^\top(v-u)$ and $V=\sum_j p_j(h_j-M)^2$. By
\eqref{eq:equil}, including its pairing with $h$,
\begin{equation}\label{eq:means}
  u\le4p,\quad v\le 2p/\alpha,\quad h\le2\one,\quad
  u^\top h=M-V-\alpha J .
\end{equation}

\subsection{Large columns}
There is a nonnegative vector $L$ on $K$, distinct from the
matrices $L^k$, such that
\begin{equation}\label{eq:large}
                Z_{yj}\le8+L_j,\qquad p^\top L\le4d.
\end{equation}
In fact write $G=G^K(p)$, $A=G^\top p$. By
\eqref{eq:network-triangle}, $Z_{yj}\le Z_{yi}+G_{ij}$ for
$i\in K$. Averaging over $i\sim p$ gives $Z_{yj}\le1+A_j$.
Now add $y$ at width $\tau>0$ if external and let $f$ be the
resulting row at output $i$. By the same triangle, restriction
and substitution,
\[
 f_j\le G_{ij},\quad f_j\le f_y+Z_{yj},\quad
 f_y\le G_{i*} b_y+e_y/\tau,\quad
 \sum_j p_j(G_{ij}-f_j)\le \tau G_{i*} b_y .
\]
The last sum is $\tau f_y-e_y$ for external $y$ by Euler and
zero otherwise. Take $L_j=\E(G_{ij}-f_j)$ for independent
$i\sim p,y\sim\mu$. Thus
\[
 A_j\le h_j+A^\top u+d/\tau+L_j,\qquad
 p^\top L\le \tau A^\top u\le4\tau
\]
since $A^\top p=\delta(K)$. Set $\tau=d$ or take the limit as
$\tau\downarrow0$ when $d=0$. This proves \eqref{eq:large}.
The same calculation at output $y$ with $k$ added gives
\begin{equation}\label{eq:loss}
 0\le F_y^k\le Z_y,\qquad (Z_y-F_y^k)p\le s Z_y b_k+e_k .
\end{equation}
Here we only use monotonicity of $\delta$ under the addition to
$K+y$. The increment of $\delta$ need not be $e_k$.

\subsection{Paying for the projection}
For vectors $z_x$ on $K$ write
$\Delta_z=(\E_{\ed}-\E_{\ind}) Z_Y z_X$. Define
\[
 \Lambda=\E_{\ed}\big[\kappa_F(q_X)/s+(Z_Y-F_Y^k)b_X\big]\ge0.
\]
We claim
\begin{equation}\label{eq:saved}
 \frac{R}{1+6s}\le M-V-\alpha J+\Delta_b+(\log2)D_0-\Lambda,
 \qquad c\le\tfrac{10}{3}\Lambda .
\end{equation}
Draw a further neighbor $k'$ of $Y$ independently of $k$ given
$X,Y$. Apply \eqref{eq:wire} at the retained widths plus $2s$
at both endpoints and $s$ at each of $k,k'$ outside $K$.
Widths add on coincidences and total at most $1+6s$.
At output $y$ remove the extra width at $k'$ by monotonicity.
The price at $x\ne y$ is at most
\[
                F_y^k b_x-\kappa_F(q_x)/s+(\log2)e_x/s .
\]
Indeed bound the derivative by the secant between extra widths
$s$ and $2s$ at $x$. Starting at the latter, move $s$ of this
width to $K$ by $b_x$. The decrease of profile is at most
$e_x\int_s^{2s}dt/t$ by \eqref{eq:action}. The remaining
increment in direction $q_x$ at the lower width is bounded by
$P_F(p+q_x)-P_F(p)$ by integrating restriction and monotonicity.
This also works for $k=x$ and for $x\in K$. For a loop the
display is nonnegative. The opposite endpoint gives the same
expectation by symmetry. This proves the first assertion of
\eqref{eq:saved} by \eqref{eq:means}.

At output $k$ integrate the profile derivative from $p+w$ to
$p+q_x$. At fraction $r$ along this segment, \eqref{eq:project}
and \eqref{eq:admissible-network} bound that derivative by
\[
 \sum_{i\in I}\frac{t_i p_i^2}{p_i+(1-r)w_i+r q_{x,i}}
       \le c_{kx}/(2-r),
\]
since $w_i=p_i$ wherever $t_i>0$. Consequently
$\kappa_{Z_k}(q_x)\ge(1-\log2)c_{kx}+\kappa_{Z_k}(w)$.
By integration of restriction along any nonnegative $q$,
\begin{equation}\label{eq:retained}
 \kappa_Z(q)\le\kappa_F(q)+(Z_y-F_y^k)q .
\end{equation}
Now $(X,k)$ has the same law as $(X,Y)$, so
$(1-\log2)c\le\E_{\ed}\kappa_{Z_Y}(q_X)/s\le\Lambda$.
This proves \eqref{eq:saved}.

For later use, at retained widths $p'\ge p$ let $f$
be the full row of $F_y^k$ at $p'$ including its entry at $k$.
Then $f_k\le Z_y b_k+e_k/s$ by substitution or monotonicity.
Hence
\begin{equation}\label{eq:tangent}
 f|_K(q_x-w)\le c_{kx}+\ell(Z_y b_k+e_k/s)
\end{equation}
by \eqref{eq:admissible-network} and \eqref{eq:project}.
At $p'=p$ this gives
\begin{equation}\label{eq:side}
 Z_y\big(b_x-(w+\ell b_k)/s\big)
 \le c_{kx}/s+(Z_y-F_y^k)b_x+\ell e_k/s^2,
\end{equation}
using $F_y^k w\le Z_y w$. At $p'=p+w$ concavity bounds
$P_F(p+q_x)-P_F(p+w)$ by \eqref{eq:tangent}. Thus
\eqref{eq:retained} for $w$ yields
\begin{equation}\label{eq:gain}
 \kappa_Z(w)\le\kappa_F(q_x)+(Z_y-F_y^k)q_x
       +Z_y(w+\ell b_k-q_x)+c_{kx}+\ell e_k/s .
\end{equation}
\section{Covariance estimates}\label{sec:finish}

For a real matrix $N$ write
$\mathcal D(N)=(\E_{\ed}-\E_{\ind})N_{YX}$. We use
\begin{equation}\label{eq:rank}
 |\mathcal D(N)|\le \rho\sqrt{\operatorname{rank}N}\,
             \big(\E_{\ind}N_{YX}^2\big)^{1/2}.
\end{equation}
Indeed the discrepancy of an inner product $N_{yx}=f_y^\top g_x$
is bounded by $\rho(\E\|f_Y\|^2\,\E\|g_X\|^2)^{1/2}$ by centering
each coordinate and applying Cauchy--Schwarz. Apply this to each
term of the singular value decomposition in the marginal
$L^2$ spaces, then bound the sum of singular values by their
Euclidean norm times the square root of the rank.

\subsection{Changing the assignment}
Put
\[
 A=8s+4d+\rho\sqrt{m(16s+8d)},\quad
 U=\Lambda+2(c+D_0+A)+J,\quad
 E_{yx}=Z_y(b_x-v_x),\quad \gamma=\mathcal D(E).
\]
We first show
\begin{equation}\label{eq:resid}
 A\le10T,\qquad U\ge\Lambda,\qquad
 |\gamma|\le4\sqrt{QU}+23T\le U+27T .
\end{equation}

Average \eqref{eq:side} over $k$ given $x$ to bound $E_{yx}$
above. Under the product law the first and last terms on the
right have means at most $c$ and $D_0$. For the middle term
write $T_k=\E_{y\sim\mu}(Z_y-F_y^k)$, whose entries are in $[0,2]$
by \eqref{eq:means}. For \emph{independent} $k,X$,
\[
 \E T_k b_X\le4\E_{k,y}(Z_y-F_y^k)p\le4(2s+d)
\]
by \eqref{eq:loss} and $h\le2\one$. The corresponding second
moment is at most $16s+8d$. The matrix $(T_k b_x)_{k,x}$
has rank at most $m$, so \eqref{eq:rank} bounds its mean under
the \emph{actual} law of $(k,X)$ by $A$. Since $m\rho^2\le Q$,
the square-root term in $A$ is at most
$4\sqrt{Q(s+D_0)}\le2T$.

The product mean of $E$ is $-J$ and that of its positive part
is at most $c+D_0+A$. Thus $\E_{\ind}|E|\le U-\Lambda$, in
particular $U\ge\Lambda$. Since
$|E_{yx}|\le8+L^\top(b_x+v_x)$ and $\E_y|E_{yx}|\le4$,
\[
 \E_{\ind} E^2\le8U+4L^\top(u+v)\le8U+64d/\alpha .
\]
The rank is at most $m$. Apply \eqref{eq:rank}, $m\rho^2\le Q$
and $4\sqrt{QU}\le U+4Q$ to obtain \eqref{eq:resid}.

\subsection{A quadratic form at an independent output}
Define $\beta_z=\E_{\ind} z_X^\top B^Y z_X$.
We claim
\begin{equation}\label{eq:quad}
                      s\beta_v\le64U+896T .
\end{equation}
First average \eqref{eq:gain} on the edge. Conditional independence
of $Y,k$ given $X$ identifies the mean of $Z_Y(w+\ell b_k-q_X)/s$
as $J-\gamma$. Thus
\[
 \E_{\ed}\kappa_Z(w)/s
       \le\Lambda+c+D_0+J-\gamma\le U+|\gamma| .
\]
Since $0\le w\le p$, \eqref{eq:network-curvature} gives
$\kappa_Z(w)\ge w^\top B^Yw/8$. Jensen over $k$ therefore yields
\[
     s\E_{\ed}a_X^\top B^Y a_X\le8(U+|\gamma|).
\]

To transfer this bound to independence put
$P_0=\operatorname{diag}(p_j/(8+L_j))$ and $H=\E a_Xa_X^\top$.
We have $B^yP_0 B^y\preceq B^y$. Indeed, entrywise nonnegativity
and $B^yp=Z_y^\top$ give $B^y\preceq P_0^{-1}$ by applying
$2z_i z_j\le z_i^2p_j/p_i+z_j^2p_i/p_j$ in the quadratic form.
Factor $a_X^\top B^Y a_X$ as the Frobenius inner product of
\[
       H^{1/2}B^Y P_0^{1/2},\qquad
       (H^+)^{1/2}a_X a_X^\top P_0^{-1/2},
\]
where $H^+$ is the Moore--Penrose inverse. This works since
$a_X$ lies in the range of $H$. The first expected squared norm
is at most $\beta_a$. For the second, use $\E a_X^\top H^+ a_X
=\operatorname{rank} H\le m$ and
\[
 a_x^\top P_0^{-1}a_x\le(8+L^\top a_x)/s
                \le(8+4D_0)/s ,
\]
since $\one^\top a_x\le1$ and $s a_x\le p$. The inner product
bound gives
\[
 \beta_a\le\E_{\ed}a_X^\top B^Y a_X+
     \rho\sqrt{\beta_a(8+4D_0)m/s}.
\]
Consequently $s\beta_a\le16(U+|\gamma|)+(8+4D_0)m\rho^2
\le32U+440T$ by \eqref{eq:resid}.

For the restored mass, $r_x\le\widetilde b_x=\sum_k\Pi_{xk}b_k$.
The matrix $B^y$ is entrywise nonnegative. At fixed $y$, applying
the correlation norm to the centered coordinates of
$(B^y)^{1/2} b_k$ gives
\[
 \E_X r_X^\top B^y r_X\le
 \E_X\widetilde b_X^\top B^y\widetilde b_X
 \le u^\top B^y u+\rho^2\E_k b_k^\top B^y b_k .
\]
The first term on the right averages to at most $4u^\top h\le8$.
For the second use convexity to bound $\E_k b_k^\top B^y b_k$
by $\sum_j u_j B^y_{jj}\le4\sum_j Z_{yj}$, of mean at most
$8m$. Thus $\beta_v\le2\beta_a+16+16m\rho^2$, proving
\eqref{eq:quad} since $s\le1$ and $s+m\rho^2\le T$.

\subsection{Factoring the linear term}
In this step use a fresh $k\sim\mu$ independent of $(X,Y)$.
The vectors $v_x$ have already been computed using the neighbor
law. Put $g=Z_k^\top$ and $r^k=\min(8,g)$, both extended by zero
at $k$. Let $f$ be the column of prices of $F_y^k$ on $K+k$,
including $k$. With $r=r^k$ and coordinatewise products,
\[
 (rf)^\top\mathcal L^k(rf)
  =(r^2 f)^\top\mathcal L^k f+
    \sum_{i<j}c_{ij} f_i f_j(r_i-r_j)^2,
\]
by expansion on each edge of conductance $c_{ij}=-\mathcal L^k_{ij}$.
The first term is at most $64$ by \eqref{eq:admissible-network},
$r_k=0$ and $F_y^k p\le1$. In the sum, for unequal $r$ take $i$
at the lower value, so $j\in K$ and $g_i<8$. By the triangle
and substitution,
\[
 f_i\le f_k+g_i\le16+b_k^\top L+e_k/s,\qquad \E_y f_j\le2 .
\]
Since $r^\top\mathcal L^k r\le g^\top\mathcal L^k g=Z_kp\le1$,
\[
 \E_{k,y}(rf)^\top\mathcal L^k(rf)
 \le64+2(16+u^\top L+D_0)\le96+32d+2D_0 .
\]
Decompose $M Z=N+T'+U'$ where, on $K$,
\[
 \bar h=\E_k r^k,\quad N_{yj}=\E_k r^k_j (F_y^k)_j,\quad
 T'_{yj}=\bar h_j Z_{yj}-N_{yj},\quad U'_{yj}=(M-\bar h_j)Z_{yj}.
\]
For fixed $k$ on the genuine block factor $(rf)^\top v_x$
as the inner product of $(L^k)^{1/2}(rf)$ and $(B^k)^{1/2}v_x$.
The dummy contributes zero. Apply the inner product bound and
then Cauchy--Schwarz in $k$. The discrepancy of $N_Y v_X$ costs
at most $\rho\sqrt{(96+32d+2D_0)\beta_v}$.

For the other terms take squared norms in the product law
$\mu\otimes v$. We have $0\le T'\le2Z$, each column mean at
most four and $\E_y T'_y v\le(16/\alpha)(2s+d)$ by
\eqref{eq:loss}. Also $0\le h-\bar h\le\min(2,L)$, giving
$\sum_j v_j(M-\bar h_j)^2\le (4V+32d)/\alpha$ by
\eqref{eq:means} and \eqref{eq:large}. Applying
$(T'_{yj})^2\le(16+2L_j)T'_{yj}$ and
$\E_y Z_{yj}^2\le16+2L_j$ with $|M-\bar h_j|\le2$ gives
\[
 \|T'\|_2^2\le(1024s+640d)/(2\alpha),\qquad
 \|U'\|_2^2\le(128V+1152d)/(2\alpha).
\]
The matrix $(T'_y+U'_y)v_x$ has rank at most $m$, and its
product second moment is at most $2\|T'\|_2^2+2\|U'\|_2^2$
by Jensen. Combining with \eqref{eq:rank} proves
\[
 M|\Delta_v|\le \rho\left[
   \sqrt{(96+32d+2D_0)\beta_v}
   +\sqrt{m(2048s+256V+3584d)/(2\alpha)}\right].
\]

\subsection{Conclusion of the proof of Proposition~\ref{prop:local}}
By \eqref{eq:quad}, $96+32d+2D_0\le128(1+D_0)$ and $m\rho^2\le Q$,
the first term including $\rho$ is at most $91\sqrt{QU}+339T$
and the second at most $32\sqrt{QV}+120T$. Use $M\ge1/2$
and $\Delta_b=\Delta_v+\gamma$ in \eqref{eq:resid} to obtain
\[
 |\Delta_b|\le186\sqrt{QU}+64\sqrt{QV}+941T.
\]
Since $\alpha=1/8$ and $c\le10\Lambda/3$,
\[
 -\alpha J-\Lambda=-U/8+(c+D_0+A)/4-7\Lambda/8
                   \le -U/8+11T/4 .
\]
Insert these bounds into \eqref{eq:saved}. Completing the squares
gives $186\sqrt{QU}-U/8\le69192 Q$ and
$64\sqrt{QV}-V\le1024 Q$. The combined error is below
$72000 T$, proving \eqref{eq:local}.\hfill$\square$

\section*{Research disclosure}
AI agents using OpenAI Codex developed the arguments and manuscript and
performed computational checks and AI review. Lean verifies selected scalar
steps. The analytic proof and the use of the cited tensor inputs are
outside that formalization. No independent human verification is claimed.

\end{document}